\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.17in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
pdftitle={Alternating quotients of graph automorphism groups},pdfauthor={David Ganz}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\im}{im}
\newcommand{\eps}{\varepsilon}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexid}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\fix}[1]{A_{(#1)}}
\newcommand{\cl}[1]{G^{(#1)}}
\newcommand{\BB}{B_n}
\title{\bfseries Alternating quotients of graph\\ automorphism groups}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How small can a finite simple graph be if its full automorphism
group maps onto $A_n$? Write $B_n=\binom n{\lfloor n/2\rfloor}$.
We prove that the minimum lies between $B_n$ and $n+4B_n$ for
$n\ge20$, giving an affirmative answer to Babai's Conjecture 16.2.
The lower bound allows arbitrary kernels. The upper bound uses
a central kernel of order two and improves to $n+2B_n$ when
$n\equiv0,1\pmod4$. The main step is a consistency theorem for
cosets of possibly nonabelian groups. It permits us to realize an odd
permutation on the kernel orbits by a permutation preserving all
orbitals on points. For fixed relational arity $r\ge2$ the corresponding
minimum is of order $\binom n{\lfloor n/r\rfloor}$. We also show that
large alternating chief factors of a graph automorphism group force
independent sign characters below the binary size threshold.
\end{abstract}
\tableofcontents

\section{The quotient problem}

The edgeless graph on $n$ points admits all even permutations of
its vertices. It admits every odd permutation as well. Suppose that
one may add vertices and edges but requires the original points to
form an invariant set on which the induced permutations are
\emph{exactly} the even permutations. How many vertices are needed?
Allowing several automorphisms to induce the same permutation makes
this a question about a quotient of the full automorphism group.
One can go further and drop the requirement that the quotient
arise from any distinguished set of points.

Let $m(n)$ be the least possible order of a finite simple undirected
graph $X$ admitting an epimorphism
\[
                       \pi:\Aut(X)\longrightarrow A_n .
\]
All automorphisms count, and there are no vertex colors. Put
$s=\lfloor n/2\rfloor$ and $\BB=\binom ns$.

\begin{theorem}\label{thm:main}
For every $n\ge20$,
\[
               \BB\ \leq\ m(n)\ \leq\ n+4\BB .
\]
For $n\equiv0,1\pmod4$ the upper bound can be replaced by $n+2\BB$.
In both constructions the full automorphism group is $A_n\times C_2$,
with an orbit of $n$ points on which the first factor acts naturally
and the second factor acts trivially.
\end{theorem}

By Stirling's formula the order of growth is $2^n/\sqrt n$.
Babai \cite[Conjecture 16.2]{Tucker} asked for a constant $C>1$
giving a lower bound $C^n$ for all $n\ge3$. The theorem gives, for
example, $C=2^{1/10}$. Indeed $\BB\ge2^n/(n+1)\ge2^{n/2}$ for
$n\ge20$, with the second inequality following by induction. For
$3\le n<20$, the group order is at least $n!/2>(n-1)!$, so at
least $n$ points are needed, and $n\ge2^{n/10}$.

The comparison with two other questions is useful. Liebeck
\cite{Liebeck} proved a lower bound $2^n-n-2$ for $n\ge13$ when
the full automorphism group is isomorphic to $A_n$, as recorded in
\cite[Section 16]{Tucker}. Thus even a central involution can
permit a saving of order $\sqrt n$. At the other extreme one
can ask for a faithful permutation representation of an extension,
without asking that its image be the full group of a graph.
There are even nonsplit extensions with alternating quotient
and faithful actions of quadratic degree \cite{GL}. Our lower bound
uses the fact that graph automorphisms are determined by the
binary relations they preserve.

\subsection{What must be synchronized}

Write $G=\Aut(X)$, $K=\ker\pi$. The $K$-orbits will be called
fibres. The quotient permutes these fibres. In a small action, the
stabilizer of a typical fibre contains the even permutations fixing
a small set of letters, its support. Suppose we want to imitate an odd
permutation $\sigma$ on the fibres. On a pair of supports whose union
misses two letters, $\sigma$ can be replaced by an even permutation
having the same restriction. Any lift in $G$ maps the two fibres
to the desired places.

There is a compatibility problem. One pair might require a particular
bijection on a fibre and another pair a different bijection. The
unknowns in our argument are the internal corrections to these
bijections. We show that each requirement on a pair is a coset
constraint and that the family of subgroups underlying the constraints
has a strong symmetry. This symmetry makes it possible to extend
local solutions without choosing compatible lifts of the alternating
group. In particular we never assume a section of $\pi$.

The construction in Section~\ref{sec:graphs} illustrates the obstruction
from the other direction. A choice of orientation on each half of a
partition of the letters can test the sign of a permutation on their
union. The signs on two halves can be reversed simultaneously without
changing that test. We arrange for this common reversal to be the only
remaining freedom.

\subsection{Further results and related work}

For a group $G\le\Sym(\Omega)$ the $r$-closure consists of the
permutations preserving each orbit on ordered $r$-tuples. We use this
classical language of invariant relations \cite{Wielandt,Pon}. A
line of work studies the composition factors of a group and its
closure, including primitive groups \cite{PS} and the preservation
of exclusion of alternating sections at arities at least four
\cite{PSV}. For the algorithmic problem of finding closures see
\cite{PV}. Here an alternating quotient is present at the outset.
Our question is when the closure must contain elements acting
outside that quotient on the fibre set.

We obtain three additional conclusions.
\begin{enumerate}
\item For a finite relational structure of fixed maximum arity $r\ge2$,
the minimum domain size with alternating quotient is
$\Theta_r(\binom n{\lfloor n/r\rfloor})$. At a budget of $O(n^k)$
points for fixed positive integer $k$, the least possible arity has
leading term $n/k$. Counting the listed tuples changes the conclusion
substantially (Section~\ref{sec:arity}).
\item Let $G$ be the automorphism group of a graph on fewer than $\BB$
vertices, $n\ge20$. If a chief factor is $A_n^t$, the conjugation
action contains independent outer signs on all $t$ components.
Each such chief level yields an independent character of $G$.
In particular, if the abelianization of $G$ has odd order, even
the occurrence of $A_n$ as a composition factor forces at least
$\BB$ vertices (Section~\ref{sec:chief}).
\item An encoding inducing every even comparison must obey the
vertex lower bound already on the empty graph. Deciding whether
an even comparison exists admits polynomial-time Turing reductions
in both directions with ordinary graph isomorphism
(Section~\ref{sec:comparison}).
\end{enumerate}

Small supports are familiar in the theory of symmetric circuits
\cite{AD}. Here we need the full small-index range, including an
exceptional action on partitions into two equal parts. We use the
small-index theorem of Dixon and Mortimer \cite[Theorem 5.2A]{DM}
and Babai's unaffected stabilizer theorem \cite[Theorem 8.3.5]{GI}.
The argument for simultaneous lifting in Section~\ref{sec:support}
is closely related to the proof of the five-letter lifting lemma in
\cite[Appendix B, Lemma B.2]{RC}. That proof already uses correction
on each kernel orbit followed by intersection of normal subgroups.
A related use of the unaffected stabilizer theorem for bounded arity
appears in \cite[Remark 3.7]{Werby}. For algorithmic uses of alternating
chief factors in graph comparison see also \cite{Ye}.

The consistency result of Section~\ref{sec:cosets} concerns systems
with many variables per label set. A single label set may induce
arbitrarily many constraints. This differs from a bound on the number
of variables checked by a constraint algorithm. For the general
algorithmic setting see work on Mal'tsev constraints \cite{BD}, local
consistency reductions \cite{DO} and cohomological consistency for
coset problems \cite{Goel}. Our hypothesis concerns symmetries of
the subgroups alone. Its precise form matters even over $\mathbb F_2$.

\section{Graphs of oriented subsets}\label{sec:graphs}

\subsection{Orientation conventions}

Let $L=[n]$. For any nonempty subset $S$ of $L$ an orientation is
one of the two generators of the top exterior power of the free
abelian group on $S$. Thus an orientation may be represented by a
signed ordering. Reordering the letters multiplies the sign by the
sign of the reordering. In particular a singleton has two orientations.
A bijection $f:S\to S'$ gives natural transport $u\mapsto f_*u$.

For $p\in S$ with $|S|\ge2$ define $D_p u$ by
\[
                         u=(D_p u)\wedge p .
\]
We identify a letter with its basis element. Moving the deleted
letter to the end accounts for the sign. Two consequences used
repeatedly are
\[
 D_{f(p)}(f_*u)=f_*(D_p u),\qquad D_p(-u)=-D_p u .
\]
Fix an orientation $\lambda$ on $L$. For any $\sigma\in S_n$ we have
$\sigma_*\lambda=\sgn(\sigma)\lambda$.

For supports $S,T$ of equal size differing in one letter we use the
exchange bijection fixing $S\cap T$ and matching the remaining letters.
A simultaneous relabeling carries this bijection to the corresponding
exchange between the new supports. Consequently the two orientations
over $S$ and those over $T$ are naturally joined by a matching. The
graph of $k$-sets with edges given by a single exchange is connected
for $1\le k<n$. To reach a target set, successively exchange a letter
outside the target for a missing target letter.

\subsection{Two layers}

Set $a=s$ and $b=n-a$. Take $L$ as a set of vertices. In addition
take a layer $U$ of the oriented $a$-sets and a layer $V$ of the
oriented $b$-sets, disjoint even when $a=b$. The vertex count is
$n+4\BB$. Use the following unordered edges and no others.
\begin{enumerate}
\item Join each oriented vertex to all the points of its support.
\item In $U$ use the exchange matchings. Put no edges within $V$.
\item Between layers with $a=b$, match equal supports with equal
orientations. When $b=a+1$, join $(S,u)$ in $U$ to $(T,v)$ in $V$
for $S\subset T$ if $u=D_p v$ for $T\setminus S=\{p\}$.
\item Between layers on complementary supports join the vertices if
$u\wedge v=\lambda$, using the layer order $U,V$.
\end{enumerate}
The last two rules concern disjoint classes of pairs. This is why
we ask for the layer order in the last rule even though the graph
is undirected.

\begin{lemma}\label{lem:degrees}
For $n\ge20$ the three classes $L,U,V$ are invariant under every
automorphism of this uncolored graph.
\end{lemma}
\begin{proof}
Each point has degree
$2\binom{n-1}{a-1}+2\binom{n-1}{b-1}=2\BB$.
The other degrees are
\[
\begin{array}{c|cc}
 &U&V\\ \hline
 b=a   &a+ab+2& b+2\\
 b=a+1 &a+ab+b+1&2b+1 .
\end{array}
\]
Indeed the exchange matchings give $ab$ neighbors, one for each
replacement. In the second row a smaller support can be enlarged
in $b$ ways and a larger one reduced in $b$ ways. Each complement
test permits one neighbor. The two layer degrees differ and both
are less than $2\BB$ since $\BB\ge\binom n3$.
\end{proof}

\begin{proposition}\label{prop:two}
The group of the two-layer graph is $A_n\times C_2$.
\end{proposition}
\begin{proof}
An automorphism acts on $L$ by a permutation $\sigma$. Incidence
forces the image of every support $S$ to be $\sigma S$. Relative to
transport by $\sigma$, the map on the two orientations over each
support has a sign $\eps_U(S)$ or $\eps_V(S)$. This holds regardless
of whether natural transport alone is a graph automorphism.

An exchange matching between $S$ and $T$ is preserved exactly when
$\eps_U(S)=\eps_U(T)$, by naturality of exchange. Connectivity
therefore gives a common sign on $U$. Every support in $V$ occurs
in an equality or deletion matching with one in $U$. The displayed
identities for deletion imply equality of the two signs across each
such matching. All signs are consequently a single $\eps$.

On a complement edge the wedge of the image orientations is
$\eps^2\sigma_*\lambda=\sgn(\sigma)\lambda$. Hence $\sigma$ is even.
Conversely every even permutation acting by transport preserves
each rule, as does reversing all orientations. These actions commute
and intersect trivially since the even action is faithful on $L$.
They exhaust the possibilities just listed.
\end{proof}

\subsection{One layer in two residue classes}

Suppose $n=4q$ or $4q+1$. Use just one layer of oriented
$k$-subsets with $k=\lceil n/2\rceil$, together with the points,
the incidence edges and the exchange matchings. Add one further
type of edge.
\begin{itemize}
\item If $n=4q$, join complementary supports with $u\wedge v=\lambda$.
Switching the two factors has sign $(-1)^{k^2}=1$.
\item If $n=4q+1$, use pairs of supports meeting in exactly one letter
$p$, with
\[
                   (D_p u)\wedge(D_p v)\wedge p=\lambda .
\]
The two deleted supports have even size $2q$, so this is again
symmetric in the two vertices.
\end{itemize}
In the second rule the union is automatically $L$. The common letter
is included once in the test, which is essential for equivariance
under all relabelings.

\begin{proposition}\label{prop:one}
These graphs have $n+2\BB$ vertices and full group $A_n\times C_2$.
\end{proposition}
\begin{proof}
Point degrees are $2\binom{n-1}{k-1}\ge\BB$. Oriented vertices
have degree $k+k(n-k)+1$ for even $n$ and $k+k(n-k)+k$ for odd
$n$. Indeed in the odd case each choice of $p$ in the first support
determines the other support and one permitted orientation. Both
degrees are below $\binom n3$ in the range at issue. Thus points
are distinguished and support intersections distinguish the edge
types. The exchange constraints give a common flip as before. Each
new test is equivariant and uses the common sign twice, so its
preservation forces the point permutation to be even. The converse
again follows from the definitions.
\end{proof}

In the other two residue classes swapping the two equal-sized
disjoint parts in these tests reverses the prescribed orientation.
Using distinct layers avoids this issue. We make no assertion of
optimality for the leading constants.

\section{Local consistency for systems of cosets}\label{sec:cosets}

\subsection{The hypothesis}

Let $L$ be a finite set of labels, $|L|=m$. We have a finite set
$V$ of variables. Variable $i$ has a group $H_i$ of values and a
specified support $S_i\subseteq L$ with $|S_i|\le d$. Distinct
variables may have the same support, including the empty support.
Write $H_I=\prod_{i\in I}H_i$. For each $I\subseteq V$ with
$1\le |I|\le r$ the permitted values on $I$ form a left coset
\[
                          a_I C_I\subseteq H_I .
\]
The translating tuple $a_I$ need not agree with the tuple used on
any other set. For an unconstrained set take $C_I=H_I$.
An assignment is a tuple $h\in H_V$. It is a solution if
$h|_I\in a_I C_I$ for every $I$. Products of assignments are
coordinatewise and their order matters.

For $U\subseteq L$ put $V[U]=\{i:S_i\subseteq U\}$. Restriction to
$U$ keeps precisely $V[U]$ and the constraints entirely on those
variables. We call the restriction soluble if it has a solution.
A homogeneous solution satisfies the constraints with all $a_I$
replaced by identity elements.

\begin{definition}
A homogeneous lift of $\tau\in\Sym(L)$ consists of a permutation
$\rho$ of $V$ and isomorphisms $\alpha_i:H_i\to H_{\rho i}$ such that
$S_{\rho i}=\tau S_i$ and the product of the $\alpha_i$, with the
induced reindexing, takes $C_I$ onto $C_{\rho I}$ for every $I$.
A lift is \emph{trivial over $T$} if $\rho i=i$ and
$\alpha_i=\mathrm{id}_{H_i}$ for all $i\in V[T]$.
\end{definition}

The following property will be denoted by $(*)$.
\begin{quote}
For every $T$ of size at most $rd$, every even permutation of
$L$ fixing $T$ pointwise has a homogeneous lift trivial over $T$.
\end{quote}
The choice of lift may depend on $T$. There is no condition on the
translates $a_I$ and no requirement that the choices compose.

\begin{theorem}[Consistency on labels]\label{thm:cosets}
Suppose $r\ge2$, $d\ge0$ and $(*)$ holds. If every restriction to at
most $rd+2$ labels is soluble, the full instance is soluble.
Moreover, when $m\ge rd+3$, any solution on the restriction obtained
by deleting one label extends to the full instance.
\end{theorem}

Two elementary facts about left cosets explain the proof. If $u,v$
belong to $aC$ then $u^{-1}v\in C$, and $uh\in aC$ for any $h\in C$.
Also a nonempty intersection of left cosets is a left coset of the
intersection of their subgroups. Indeed, use any point of the
intersection as the common translating element. These observations
hold for arbitrary groups.

The issue in eliminating one label is a loss of symmetry after
substitution. The old values can be very asymmetric. Rather than
transport those values, we will transport subgroups, and prove
equality of two resulting cosets by finding a common point.

\subsection{One-label extension on small sets}

We prove Theorem~\ref{thm:cosets} by induction on $d$, and for fixed
$d$ by induction on $m$. If $d=0$ the empty label set already supports
the full instance. For $m\le rd+2$ the conclusion is immediate.
Suppose $d\ge1$ and $m\ge rd+3$. Choose $x\in L$, put
$L'=L\setminus\{x\}$, and call variables in $V[L']$ old and all
other variables new. A lift for an even permutation on $L'$ is
obtained by extending the permutation to fix $x$ and restricting a
lift to the old family. This preserves $(*)$ on $L'$. The induction
on $m$ thus gives a solution on the old variables. Fix \emph{any}
such solution $a$.

\begin{lemma}\label{lem:local}
For every $U\subseteq L'$ with $|U|\le rd$ there is a solution on
$U\cup\{x\}$ agreeing with $a$ on $V[U]$.
\end{lemma}
\begin{proof}
Choose distinct $y,z$ outside $U\cup\{x\}$ and take a local solution
$b$ on $U\cup\{x,y\}$. On $U\cup\{y\}$ both $b$ and $a$ solve the
same restrictions. Hence $b^{-1}a$ there is homogeneous. Use the
three-cycle sending $y$ to $x$, $x$ to $z$ and $z$ to $y$, with a
homogeneous lift trivial over $U$. The transported assignment $h$
is homogeneous on $U\cup\{x\}$. Its restriction to $V[U]$ remains
$b^{-1}a$. The coordinatewise product $bh$ on $U\cup\{x\}$ is the
required solution.
\end{proof}

The lemma uses $rd+2$ labels in a local solution. The extra label
$z$ is only used to get an even permutation. There is no requirement
on the values of $a$ over that label.

\subsection{Removing parameters}

For a nonempty set $I$ of new variables and a set $J$ of old
variables with $|I|+|J|\le r$, define
\[
 \begin{split}
 D_{I,J}&=\{u\in H_I:(u,a|_J)\in a_{I\cup J} C_{I\cup J}\},\\
 C^0_{I,J}&=\{v\in H_I:(v,1_J)\in C_{I\cup J}\}.
 \end{split}
\]
The union of the supports of $I\cup J$ outside $x$ has size at most
$rd-1$. Lemma~\ref{lem:local} shows $D_{I,J}$ is nonempty. It is
therefore a left coset of $C^0_{I,J}$, as is seen by dividing two
allowed tuples on the left. We want a constraint on $I$ alone, namely
\[
                           D_I=\bigcap_J D_{I,J},
\]
where $J$ ranges over all allowed old sets, including the empty set.
The existence of each separate coset says little about this
intersection. The following compression of the parameter supports is
the essential step.

\begin{lemma}\label{lem:move}
Let $F=\bigcup_{i\in I}(S_i\setminus\{x\})$. If $U\subseteq L'$ has
size $rd$ and contains $F$, then for each $J$ there is a set $J'$
of old variables supported in $U$ with $|J'|=|J|$ and
$D_{I,J}=D_{I,J'}$.
\end{lemma}
\begin{proof}
Write $B=(\bigcup_{j\in J}S_j)\setminus F$. We have
\[
               |F\cup B|\le (d-1)|I|+d|J|\le rd-1 .
\]
If $B\subseteq U$ there is nothing to do. Otherwise take
$b\in B\setminus U$ and $c\in U\setminus(F\cup B)$. A further
letter $e$ lies outside $F\cup B\cup\{x,c\}$, since $m\ge rd+3$.
Use the cycle $(b\,c\,e)$, lifted trivially over $F\cup\{x\}$.
This is permitted because
$|F|+1\le(d-1)|I|+1\le rd$. Thus $I$ and all its group values
are fixed. The lift takes $J$ to an old set $J_1$ and sends the
identity values on $J$ to the identity values on $J_1$. We deduce
\[
                           C^0_{I,J}=C^0_{I,J_1}.
\]
It would be unjustified to infer directly that it sends $a|_J$ to
$a|_{J_1}$.

Outside $x$, the two constraints together use only labels in
$F\cup B\cup\{c\}$, a set of size at most $rd$. The letter $e$ was
chosen outside the old supports, and only $b$ moved to a new place.
Lemma~\ref{lem:local} gives one solution satisfying both constraints
with all the prescribed old values. Its restriction to $I$ witnesses
a common point of the two cosets of the same subgroup. They are equal.
The number of parameter labels outside $U$ has decreased by one.
Iteration proves the assertion.
\end{proof}

\begin{corollary}\label{cor:smaller}
Every $D_I$ is a nonempty coset. With new supports $S_i'=S_i\setminus
\{x\}$, the instance on new variables with constraints $D_I$ is
soluble on every set of at most $rd$ labels in $L'$.
\end{corollary}
\begin{proof}
Enlarge the set of labels being considered to $U\subseteq L'$ of
size $rd$. Use one solution given by Lemma~\ref{lem:local} for $U$.
For every new $I$ supported there in the new sense and every $J$,
Lemma~\ref{lem:move} replaces $J$ by a parameter set in $U$ without
changing the allowed coset. Thus the values from this one solution
belong to every required $D_I$. Each $I$ is covered by some such $U$
since $|F|\le rd$. The coset assertion follows by intersection.
\end{proof}

\subsection{Descent of the symmetry}

The subgroup for $D_I$ is $\bigcap_J C^0_{I,J}$. Any homogeneous lift
whose label permutation fixes $x$ carries old variables to old
variables and new variables to new ones. It therefore transports
these intersections to the corresponding intersections, because it
preserves the identity assignments on parameters.

For $T\subseteq L'$ of size at most $r(d-1)$, extend an even
permutation fixing $T$ to fix $x$. We have
$|T\cup\{x\}|\le rd$, so a lift trivial over $T\cup\{x\}$ exists.
Its restriction to the new variables is trivial over $T$ for the
new supports. This is $(*)$ with $d$ replaced by $d-1$.
Furthermore,
\[
                           r(d-1)+2\le rd
\]
because $r\ge2$. Corollary~\ref{cor:smaller} supplies the local
hypothesis for induction on $d$. The resulting global solution on
new variables, together with $a$, satisfies every constraint. This
proves both assertions of Theorem~\ref{thm:cosets}.

\subsection{Why triviality on values is necessary}

\begin{example}\label{ex:parity}
Take $r=2$ and $d=1$. For $m\ge5$ take one variable per label, with $S_i=\{i\}$ and
\[
 H_i=\left\{h_i\in\mathbb F_2^{L\setminus\{i\}}:
                           \sum_{j\ne i}h_i(j)=0\right\}.
\]
For each unordered pair prescribe $h_i(j)+h_j(i)=c_{ij}$,
where exactly one $c_{ij}$ is one and the others vanish.
All homogeneous constraints are invariant under simultaneous
permutation of the variables and their coordinates. Every proper
label set admits a solution. Choose the two bits on each internal
pair to satisfy the equation, then adjust each retained row at a
single omitted label to give the correct row parity. The full system
is inconsistent, since summing all pair equations gives $0=1$.
\end{example}

In Example~\ref{ex:parity}, $rd+2=4$. The missing hypothesis can
be detected at a single fixed variable $i$. Setting row $j$ to zero
in the homogeneous pair subgroup recovers the kernel of evaluation
at $j$ in $H_i$. Different $j$ give different kernels, as a vector
supported at $j$ and a third coordinate shows. A permutation fixing
$i$ and moving $j$ cannot have a homogeneous lift acting identically
on $H_i$. The next section explains how to obtain precisely this
triviality from a small permutation action.

\section{Kernel orbits and small supports}\label{sec:support}

Let $G\le\Sym(\Omega)$, $M=|\Omega|$, and let
$\pi:G\twoheadrightarrow A_n$ have kernel $K$. The group acts on
the left. Let $I$ index the orbits $\Omega_i$ of $K$. The induced
action on $I$ factors through $A_n$, because $K$ is normal and acts
trivially on $I$. Write $\fix S=\Alt(L\setminus S)$, viewed as the
pointwise stabilizer of $S$ in $A_n$.

\subsection{Two permutation group inputs}

We record the forms of the two external results used below.
For the first one, the degree bound is strict.

\begin{lemma}[Babai]\label{lem:affected}
Suppose $D$ acts faithfully on a nonempty finite set of size $v$
and maps onto $A_\ell$, where $\ell>8$ and $v<2^{\ell-2}$.
Some point stabilizer has proper image in $A_\ell$. In particular
the kernel cannot be transitive.
\end{lemma}
\begin{proof}
Apply \cite[Lemma 8.3.3, or Theorem 8.3.5]{GI}. In the latter
form the threshold is $\ell>\max\{8,2+\log_2 v_0\}$ where $v_0$
is the largest orbit length, so $v_0\le v$ suffices. If all point
stabilizers mapped onto the quotient, every point would be
unaffected and the pointwise stabilizer of the whole set would map
onto $A_\ell$. Faithfulness precludes this. For a transitive kernel
one could correct any lift at any single point by an element of the
kernel, making every point unaffected.
\end{proof}

\begin{lemma}[Small index]\label{lem:index}
Let $n\ge20$, $1\le u\le n/2$, and $D\le A_n$ with
$[A_n:D]<\binom nu$. Then either
\begin{enumerate}
\item there is a set $S$, $|S|<u$, such that
$\fix S\le D\le\{\tau\in A_n:\tau S=S\}$, or
\item $n$ is even and $D$ is the full stabilizer in $A_n$ of an
unordered partition into two equal parts. Its index is $\BB/2$.
\end{enumerate}
\end{lemma}
\begin{proof}
This is \cite[Theorem 5.2A]{DM} outside the low-degree exceptions.
In the imprimitive alternative the number of unordered
bipartitions is $\BB/2$. The alternating group is transitive on them
since one can change the parity of a map by interchanging two
letters in a block. A proper subgroup of a partition stabilizer
already has index at least $\BB$ in $A_n$ and is excluded here.
\end{proof}

In the first case the support $S$ is determined by $D$.
The complement is an orbit of $D$ of size greater than $n/2$,
so it is its unique orbit of that size. In the second case $D$
is transitive on $L$. Indeed it contains independent alternating
groups within the blocks, and some even permutation interchanges
the blocks. The partition is also determined by $D$. Each of the
two alternating groups on the halves is perfect and must act
trivially on the two blocks of any invariant bipartition. Their
orbits force the two original halves to remain intact.

\subsection{The action on indices}

Assume $n\ge20$ and $M<\BB$. The ratios
$\binom n{\lfloor n/2\rfloor}/2^n$ do not increase with $n$, as
is seen by comparing consecutive even and odd values. At $n=10$
the ratio is $252/1024<1/4$. Thus
\[
                              M<2^{n-2}.
\]
If every fibre were invariant under $G$, one could first lift an
arbitrary even permutation, then correct its effect on any chosen
point by an element of $K$ acting inside that fibre. Every point
stabilizer would have full image, contrary to Lemma~\ref{lem:affected}.
The $A_n$-action on $I$ is therefore nontrivial, hence faithful
by simplicity.

Apply Lemma~\ref{lem:index} with $u=s$ to the stabilizer of $i$
in $A_n$, whose index is at most $M$. Call $i$ ordinary if the
first alternative holds, and exceptional otherwise. Denote the
ordinary support by $S_i$ and its size by $s_i$. Uniqueness shows
that the supports are equivariant under $A_n$. The exceptional
indices in any one orbit may be identified equivariantly with the
unordered equipartitions by the second alternative.

\begin{lemma}\label{lem:extension}
The $A_n$-action on $I$ has a faithful extension to $S_n$ in which
every permutation of $I$ centralizing $A_n$ also centralizes the
extended action.
\end{lemma}
\begin{proof}
For an ordinary $i$ and $\sigma\in S_n$ choose an even permutation
$\tau$ agreeing with $\sigma$ on $S_i$. There are two spare letters
on which to change parity if needed. Put $\sigma i=\tau i$.
Two choices differ on the right by a member of $\fix{S_i}$, so the
result is well defined. Its support is $\sigma S_i$. To evaluate
$\sigma_2\sigma_1$ one can compose a completion on $S_i$ with one
on $\sigma_1 S_i$, proving the action law. On exceptional orbits
use the ordinary transport of partitions within each orbit.
The extended action is faithful. Its kernel meets $A_n$ trivially,
so its commutators with $A_n$ are trivial. The centralizer of
$A_n$ in $S_n$ is trivial, for example by considering supports of
all three-cycles.

If $c$ centralizes $A_n$ on $I$, then $i$ and $ci$ have exactly
the same stabilizer in $A_n$. For ordinary indices the same even
completion can be used on both, proving $c\sigma i=\sigma ci$.
On exceptional orbits $c$ respects the uniquely determined partition
of each index, so it commutes with partition transport as well.
\end{proof}

The action of a permutation on the fibres does not specify its
action inside them. For an ordinary $i$ let $H_i\le\Sym(\Omega_i)$
be the image of $K$ on $\Omega_i$. The next lemma is the point
at which we need an individual estimate on each fibre.

\begin{lemma}[One fibre]\label{lem:one}
For every ordinary $i$, the inverse image
$D_i=\pi^{-1}(\fix{S_i})$ induces precisely $H_i$ on $\Omega_i$.
\end{lemma}
\begin{proof}
The $A_n$-orbit of $i$ contains indices over all $s_i$-subsets,
because $A_n$ is transitive on such subsets. All fibres in the
orbit have the same size. Consequently
\[
        |\Omega_i|\le \frac{M}{\binom n{s_i}}
                    <2^{n-s_i-2}.
\]
For the last inequality use $\binom n{s_i}\ge 2^{s_i}$, by choosing
one letter from each of $s_i$ disjoint pairs. Also $n-s_i>8$.

The kernel $D_i^0$ of the action of $D_i$ on $\Omega_i$ has image
normal in the simple group $\fix{S_i}$. If this image is trivial,
then $D_i^0\le K$ and the faithful group $D_i/D_i^0$ on the fibre
maps onto $A_{n-s_i}$ with transitive kernel $K/D_i^0$. This
contradicts Lemma~\ref{lem:affected} at the smaller degree. Hence
$\pi(D_i^0)=\fix{S_i}$ and $D_i=K D_i^0$, as claimed.
\end{proof}

\subsection{Simultaneous correction}

The product of the individual groups $H_i$ can be much larger than
the image of $K$ on many fibres. The following observation retains
all the dependencies between these images.

\begin{lemma}\label{lem:perfect}
Let $D$ map onto a perfect group $Q$ with kernel $K$. Suppose
$N_1,\ldots,N_t$ are normal subgroups of $D$ each mapping onto $Q$.
Then $\bigcap_j N_j$ maps onto $Q$.
\end{lemma}
\begin{proof}
For two subgroups the commutator subgroup $[N_1,N_2]$ lies in their
intersection and maps onto $[Q,Q]=Q$. Induct on $t$, taking the
empty intersection to be $D$.
\end{proof}

\begin{proposition}\label{prop:sim}
For $T\subseteq L$ with $|T|\le n-5$ every element of $\fix T$
has a lift fixing pointwise every ordinary fibre with $S_i\subseteq T$,
simultaneously.
\end{proposition}
\begin{proof}
Set $D=\pi^{-1}(\fix T)$. Each indicated fibre is invariant under
$D$. By Lemma~\ref{lem:one}, its pointwise stabilizer in $D$ maps
onto $\fix T$. In fact one can correct a lift at this fibre by
multiplication by one member of $K$. These pointwise stabilizers
are normal in $D$ and $\fix T$ is perfect since $n-|T|\ge5$.
Apply Lemma~\ref{lem:perfect}.
\end{proof}

This proof also explains why the number of fibres can be arbitrarily
large compared with the number of labels being fixed. No estimate
on the degree of the action of $D$ on their union is involved.
The individual bound was used before passing to $\fix T$, where
the number of free letters might be only five.

\section{An odd action in the closure}\label{sec:assembly}

For any permutation group $G$ on $\Omega$ and $r\ge2$, define
\[
 \cl r=\{u\in\Sym(\Omega):\ \forall\,w\in\Omega^r\
                  \exists\,g_w\in G,\quad uw=g_w w\}.
\]
Here the action on tuples is coordinatewise. This is the intersection
of the setwise stabilizers of the $G$-orbits on $\Omega^r$. The
description shows at once that $G\le\cl r$ and that $H\le G$ implies
$H^{(r)}\le\cl r$. We call $G$ $r$-closed if $G=\cl r$.

If $G$ is the full automorphism group of a structure with relations
of arity at most $r$, it is $r$-closed. Every relation is invariant
under each permutation in the displayed set, since shorter tuples
may be padded by repetitions. In particular this applies to vertex
colors and directed edges when $r=2$. A nullary relation places no
restriction on a permutation.

\subsection{Assembly on a subfamily}

Keep the hypotheses $n\ge20$ and $M<\BB$ of Section~\ref{sec:support}.
Let $I_0$ be an $A_n$-invariant family of ordinary indices
with $s_i\le d$ and $rd\le n-5$. It is invariant under the extended
action because $\sigma i$ always belongs to the $A_n$-orbit of $i$.

\begin{proposition}\label{prop:glue}
For each $\sigma\in S_n$ there are bijections
$u_i:\Omega_i\to\Omega_{\sigma i}$, $i\in I_0$, with the following
property. For every set $J\subseteq I_0$ of at most $r$ indices
there is a single element $g\in G$ satisfying
\[
       g|_{\Omega_i}=u_i\quad(i\in J),\qquad
       \pi(g)|_{T_J}=\sigma|_{T_J},\qquad
       T_J=\bigcup_{i\in J} S_i .
\]
\end{proposition}
\begin{proof}
For each $i\in I_0$ choose $f_i:\Omega_i\to\Omega_{\sigma i}$
by lifting some even completion of $\sigma|_{S_i}$. By
Lemma~\ref{lem:one} the possible restrictions of all such lifts
are exactly $f_i H_i$. Write $u_i=f_i h_i$ for the desired maps.

For a nonempty $J$ of size at most $r$ choose an even completion
on $T_J$ and a lift $g_J$ in $G$, and define
\[
       a_{J,i}=f_i^{-1}(g_J|_{\Omega_i})\in H_i,\qquad
       C_J=\im\left(K\longrightarrow\prod_{i\in J}H_i\right).
\]
The permitted corrections on $J$ are precisely $a_J C_J$.
Indeed any other admissible lift equals $g_J b$ for
$b\in\pi^{-1}(\fix{T_J})$. Proposition~\ref{prop:sim} gives $b_0$
with $\pi(b_0)=\pi(b)$ fixing every indicated fibre pointwise.
Then $b_0^{-1}b\in K$ agrees with $b$ on those fibres, since $b$
preserves them setwise. Conversely every element of $K$ gives an
admissible right adjustment. This proves the coset description.

To verify $(*)$, take $|T|\le rd$ and an even permutation fixing
$T$ pointwise. Use the lift $v$ supplied by Proposition~\ref{prop:sim}.
It permutes the fibres compatibly with supports. Conjugation by the
restrictions of $v$ transports each $H_i$ to the group on the
corresponding target fibre. Since $vKv^{-1}=K$, this transport
carries the joint image $C_J$ to the corresponding joint image.
On every fibre supported in $T$ the lift is pointwise trivial,
so the group isomorphisms there are identities. The choices
$f_i$ do not enter this verification.

Finally, on any set $U$ of at most $rd+2$ labels a single even
permutation agrees with $\sigma$ throughout $U$. There are at least
three unused letters. A lift provides compatible restrictions on
every fibre supported in $U$, hence a solution of all the coset
constraints there. By Theorem~\ref{thm:cosets} the full system on
$I_0$ is soluble. Its solution gives the required $u_i$.
\end{proof}

\begin{theorem}\label{thm:aritylower}
Suppose $n\ge20$, $r\ge2$, $d\ge0$ are integers with $rd\le n-5$.
If $G\le\Sym(\Omega)$ maps onto $A_n$ and
\[
             M<\min\left\{\binom n{d+1},\ \BB/2\right\},
\]
then $\cl r$ contains an element preserving the system of kernel
orbits and inducing any prescribed odd permutation in the extended
action of Lemma~\ref{lem:extension}. In particular $G$ is not
$r$-closed.
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:index} with $u=d+1$. Its range condition
follows from $2d\le n-5$. The partition case is excluded by
$M<\BB/2$. All ordinary supports have size at most $d$, so take
$I_0=I$ in Proposition~\ref{prop:glue}. The disjoint union of its
maps is a permutation of $\Omega$. Any ordered $r$-tuple uses at
most $r$ fibres, on which the maps agree with a single member of $G$.
Thus the permutation lies in $\cl r$. It is outside $G$ by
faithfulness of the extended action on $I$.
\end{proof}

\subsection{The full central binomial threshold}

The previous theorem loses a factor of about two in the graph case.
It also misses some ordinary indices very close to the middle layer.
Both difficulties are resolved at the level of individual fibres.

\begin{theorem}\label{thm:binary}
Let $n\ge20$ and $G\le\Sym(\Omega)$ map onto $A_n$. If $M<\BB$,
every odd permutation in the extended action on the kernel orbits
is induced by an element of $\cl 2$ preserving that orbit system.
In particular a $2$-closed group admitting this quotient has degree
at least $\BB$.
\end{theorem}
\begin{proof}
Put $d=\lfloor(n-5)/2\rfloor$. Retain the ordinary indices with
$s_i\le d$ and omit all others. An exceptional orbit has $\BB/2$
members. Since fibre sizes are constant within an orbit and
$M<\BB$, all its fibres are singletons.

An omitted ordinary index has $d+1\le s_i\le s-1$.
The ratio
\[
 \frac{\binom n{d+1}}{\BB}=
 \begin{cases}
 \dfrac{s(s-1)}{(s+1)(s+2)} & n=2s,\\[4pt]
 \dfrac{s}{s+2} & n=2s+1
 \end{cases}
\]
is greater than $1/2$ in both cases since $s\ge10$.
The orbit contains at least $\binom n{s_i}\ge\binom n{d+1}$
indices. These fibres too must be singletons.

Fix an odd $\sigma$. On the retained family apply
Proposition~\ref{prop:glue} with $r=2$. It does not require the
action on the retained indices to be faithful. On each omitted
fibre take the unique map to the singleton specified by $\sigma$.
These maps assemble to a permutation $u$ of $\Omega$. A pair of
points in retained fibres already has the required witness in $G$.

For a pair involving at least one omitted index, we first construct
an even permutation by composing $\sigma$ on the right with a
transposition. The choice must fix each ordinary support in the
pair pointwise and each indicated partition as a partition.
\begin{enumerate}
\item For two ordinary indices the union of the supports has size
at most $2(s-1)\le n-2$. Choose both letters outside this union.
\item For an ordinary index and a partition take two letters outside
the support in the same block. There are at least three letters
outside the support.
\item For two partitions take two letters in one cell of their
common refinement. There are at most four cells.
\end{enumerate}
The cases include repeated indices. Lift this even permutation to
$G$. Its maps on omitted fibres are forced. If one of the fibres is
retained, the lift agrees with $\sigma$ on the corresponding support
after projection. Its restriction to that fibre differs from the
desired bijection by a right factor in $H_i$, by
Lemma~\ref{lem:one}. Right multiplication by a suitable element of
$K$ corrects this, fixing every singleton fibre.

Thus $u\in\cl 2$ and the induced permutation on all indices is
the prescribed one. Lemma~\ref{lem:extension} puts $u$ outside $G$.
\end{proof}

The lower bound of Theorem~\ref{thm:main} follows by taking $G$ to
be the full automorphism group of a graph. Propositions~\ref{prop:two}
and \ref{prop:one} give the upper bounds. The conclusion about the
closure only concerns the subgroup generated by $G$ and a chosen
witness $u$. We do not need the entire closure to act on $I$, or an
embedding of $S_n$ in the closure lifting the induced action.

\section{Arity and description size}\label{sec:arity}

For $r\ge2$ let $m_r(n)$ be the least number of points in a finite
relational structure of maximum arity at most $r$ whose full
automorphism group has quotient $A_n$. We allow unary colors and
count the points of every color. The signature is finite and may vary.

\begin{theorem}
For fixed $r\ge2$,
\[
                  m_r(n)=\Theta_r\left(\binom n{\lfloor n/r\rfloor}\right).
\]
For $r\ge3$ the upper bound in order of growth holds with full
automorphism group $A_n$.
\end{theorem}
\begin{proof}
The binary case follows from Theorem~\ref{thm:binary} and
Proposition~\ref{prop:two}. For larger $r$ take $d=\lfloor(n-5)/r\rfloor$
in Theorem~\ref{thm:aritylower}. The index $d+1$ differs from
$\lfloor n/r\rfloor$ by a bounded amount. Ratios of consecutive
coefficients there are bounded above and below by positive constants
depending on $r$. The central coefficient is at least as large as
either one. This gives the lower bound.

Put $b=\lceil n/r\rceil$. Use the points of $L$ and both orientations
of all subsets of sizes $1$ through $b$. Color the points and the
levels separately. Distinguish the positive and negative singleton
orientations by two colors. Use incidence with points and the binary
deletion relation between consecutive levels. An oriented set $(S,u)$
is related to $(T,v)$ if $T=S\setminus\{p\}$ and $v=D_p u$.
Each automorphism is natural transport from its action on $L$.
This follows for singletons by incidence and color. Given the
assertion one level lower, the smaller support specifies the deleted
letter, and an orientation is uniquely determined by its deletion
at that letter.

Choose $r$ positive balanced sizes summing to $n$. Use an ordered
$r$-ary relation on oriented sets of the prescribed sizes whose
supports partition $L$ and whose ordered wedge equals $\lambda$.
This nonempty relation is preserved exactly by the even transports.
The number of points is
\[
                          n+2\sum_{j=1}^b\binom nj .
\]
Going down from $b$ the ratios of successive terms are at most
$b/(n-b+1)$, tending to $1/(r-1)<1$. Summing the geometric bound
gives the assertion.
\end{proof}

\begin{corollary}
Fix a positive integer $k$. For a family on $O(n^k)$ points with
full automorphism groups mapping onto $A_n$, the maximum arity $r_n$
satisfies $r_n>(n-5)/k$ for all sufficiently large $n$. Conversely
there are structures on $O_k(n^k)$ points of arity
$\lceil(n-1)/k\rceil$ with full group $A_n$ for all sufficiently
large $n$.
\end{corollary}
\begin{proof}
If $kr_n\le n-5$, use $d=k$ in Theorem~\ref{thm:aritylower},
raising $r_n$ to two if necessary. Both entries of the minimum
eventually exceed any fixed multiple of $n^k$. For the converse take
the preceding construction through size $k$ and partition $n-1$
letters into $\lceil(n-1)/k\rceil$ nonempty parts of prescribed
sizes at most $k$. In the wedge test append the unique missing
letter positively. Its identity is determined by the tuple, so it
costs no additional argument place.
\end{proof}

\begin{corollary}
For $n\ge20$ let a structure as above have $M$ points and $t$ listed
tuples, counted with their relation names. Then $M+t\ge\BB$ regardless
of arity. For each relation separately one may count the tuples
of its complement instead.
\end{corollary}
\begin{proof}
Add one point for each tuple, colored by relation name. Distinguish
the domain by a further color. For each argument position use a
separate directed binary relation from a tuple point to the indicated
entry. An automorphism of the original structure extends uniquely,
since each tuple is determined by its name and ordered entries.
Conversely every automorphism of the new structure preserves the
named lists on the domain. Thus the groups are isomorphic. Apply
Theorem~\ref{thm:binary}. Complementation of a relation preserves
its automorphism group.
\end{proof}

\section{Independent signs on chief factors}\label{sec:chief}

Let $G$ be $2$-closed of degree $M$, and fix a chief series
\[
                    1=G_0<G_1<\cdots<G_h=G .
\]
Each term is normal in $G$ and the factors are minimal nontrivial
normal subgroups in the corresponding quotients. Select the levels
$j$ for which
\[
 G_j/G_{j-1}\cong A_{n_j}^{\,t_j},\qquad
 n_j\ge20,\qquad M<B_{n_j}.
\]
Write $b$ for their number and $a=\sum_j t_j$ over these levels.

\begin{theorem}\label{thm:chief}
At each selected level the conjugation image of $G$ on the factor,
after identifying its components with $A_{n_j}$, is
\[
                          S_{n_j}^{\,t_j}\rtimes P_j ,
\]
where $P_j$ is the transitive permutation image on the components.
The products of the coordinate signs at the selected levels give
a surjective homomorphism $G\to C_2^b$. At least $a$ composition
factors of $G$ are cyclic of order two, counted with multiplicity.
\end{theorem}
\begin{proof}
Fix a selected level and put $K=G_{j-1}$, $N=G_j$, $n=n_j$,
$t=t_j$. Denote the components of $N/K$ by $D_i$ and their inverse
images in $N$ by $H_i$. Each $H_i$ acts faithfully on the original
point set and maps onto $D_i$ with the same kernel $K$. Denote by
$I$ the common set of $K$-orbits. Normality of $K$ in $G$ ensures
that $G$ permutes $I$.

Each component acts faithfully on $I$ by Section~\ref{sec:support}
applied to $H_i$. The kernel of the $N/K$-action meets every
component trivially. Its commutators with each component lie in
that intersection by normality. It is therefore central, hence
trivial since the product is centerless.

Apply Theorem~\ref{thm:binary} to $H_i$. We obtain
$u_i\in H_i^{(2)}$ acting on $I$ by the extension of an odd permutation
for component $i$. Since $H_i^{(2)}\le G^{(2)}=G$, this element
belongs to $G$ and normalizes $K$ and $N$. On $I$ each other
component centralizes $D_i$. Lemma~\ref{lem:extension} implies that
it centralizes the extended symmetric action for $i$, hence commutes
with the action of $u_i$. On $D_i$ the element $u_i$ acts by
conjugation by an odd permutation. Faithfulness transfers these
statements from permutations of $I$ to automorphisms of $N/K$.

For clarity, $\Aut(A_n)=S_n$ here follows from
Lemma~\ref{lem:index} with $u=2$. The index-$n$ subgroups are
exactly the point stabilizers. An automorphism permutes them, and
if it fixes them all, comparing the conjugation actions of an element
and its image on those stabilizers shows that they coincide.
Conjugation by $S_n$ realizes every permutation of the stabilizers.
In the direct power the simple components are precisely the minimal
nontrivial normal subgroups, by the preceding commutator argument
and simplicity.

The conjugation image thus lies in $S_n^t\rtimes P_j$. Its subgroup
from $N$ gives $A_n^t$ and the $u_i$ give independent odd actions,
yielding the entire base. Projection onto $P_j$ proves equality.
A proper orbit of components would give a proper nontrivial
$G$-invariant normal subgroup of the factor by taking their product,
contrary to the chief series condition.

The product of the coordinate signs defines a character $\chi_j$
since the top group preserves this product. For every higher selected
level $\ell>j$ the element $u_i$ just constructed fixes every
$G_{\ell-1}$-orbit setwise. Indeed at a given point it agrees with
some member of $H_i$ by applying the pair condition to a repeated
point. This member belongs to $G_j\le G_{\ell-1}$. By faithfulness
on the orbit set at level $\ell$, conjugation by $u_i$ is trivial
on the higher factor. Choose one such lift per selected level.
Evaluation of the characters on these elements gives a triangular
matrix over $\mathbb F_2$ with ones on the diagonal. This proves
surjectivity.

Finally intersect the kernels of the full conjugation actions in
descending order of selected levels. Immediately before imposing
level $j$ the intersection contains $G_j$ and the lifts for all
components at level $j$. Its image at level $j$ contains the full
normal base $S_n^t$. Factoring that base by $A_n^t$ exhibits $t$
composition factors of order two in the successive quotient.
Refining the chain and adding the contributions proves the last
assertion.
\end{proof}

\begin{corollary}
Suppose $G$ is $2$-closed with abelianization of odd order. If $A_n$
occurs as a composition factor for $n\ge20$, the degree of $G$ is
at least $\BB$.
\end{corollary}
\begin{proof}
A finite chief factor is characteristically simple and thus a direct
power of a simple group. Indeed take a minimal nontrivial normal
subgroup of the factor and its orbit under automorphisms. Their
product is characteristic and hence the whole factor. Retain
successive images only when they enlarge the product. By minimal
normality each retained image intersects the previous product
trivially and centralizes it. This gives a direct product of
isomorphic groups, each simple since its normal subgroups are
normal in the product. Refinement of a chief series and
Jordan--H\"older now put $A_n$ in a chief factor $A_n^t$. Below
$\BB$ the resulting character contradicts odd abelianization.
\end{proof}

A disjoint union of a fixed number of cliques of distinct sizes
between $n$ and $2n$ has the product of their symmetric groups as
full group. For large $n$ each alternating factor is selected.
Each contributes one character and one cyclic composition factor of
order two, giving equality in both counts. For equal cliques the
full group is a wreath product. In the base the component signs
can be varied independently, whereas interchanging two cliques
exchanges their signs. A single coordinate sign need not define
a character of the full group.

The proof also applies to an $r$-closed group for $r\ge3$ if the
size test at each selected level is replaced by the hypothesis of
Theorem~\ref{thm:aritylower} with $d=\lfloor(n_j-5)/r\rfloor$.
Use $H_i^{(r)}$ throughout, padding singletons by repetitions.

\section{Encoding comparisons}\label{sec:comparison}

For graphs on $[n]$ an even comparison is an isomorphism of positive
sign. One can ask for a graph encoding in which isomorphisms of
outputs induce exactly the even comparisons of inputs.

\begin{proposition}
For $n\ge20$ there is an assignment of a simple graph on $n+4\BB$
vertices to each input graph on $[n]$ such that restriction induces
precisely the even comparisons. Each has two extensions. Any
assignment to binary structures inducing a surjective homomorphism
on automorphism groups onto the group of even input automorphisms
requires at least $\BB$ points on the edgeless input.
\end{proposition}
\begin{proof}
Place the input edges on $L$ in the two-layer graph of
Section~\ref{sec:graphs}. The point degrees only increase. The
point set is still intrinsically distinguished and erasing the edges
internal to it recovers the fixed construction. A comparison must
therefore act by an even map of the points and a common flip, and
both flip choices work for every even input comparison. On the
edgeless input the even group is $A_n$, so the lower bound follows
from Theorem~\ref{thm:binary}.
\end{proof}

For a tensor example use the algebra $\mathbb F_3^n$ with pointwise
multiplication and the adjacency matrix as a named operator. Its
primitive nonzero idempotents are the coordinate indicators, since
an idempotent is an indicator function and a nonsingleton support
splits. Thus invertible linear comparisons preserving multiplication
are exactly the permutation matrices. Intertwining the operators
gives graph isomorphisms and determinant one imposes evenness.
A binary encoding retaining these special-linear comparisons in
the preceding sense has the same size lower bound.

The corresponding graph decision problems are polynomial time
Turing equivalent. To find a comparison with an ordinary isomorphism
oracle, individualize a vertex on the source and try its possible
images in turn, using fresh matching colors for all previous choices.
Each successful step leaves an extendible partial comparison. Colored
queries reduce to ordinary graph queries by attaching $2n+j$ new
pendant leaves to every original vertex of color $j$ with consecutive
positive color numbers. Original vertices are recognized by degree
and the leaf counts recover colors.

In the source automorphism group fix successively the first $i$
vertices pointwise. At each stage use the same procedure to find a
representative sending the next vertex to each possible image under
this stabilizer. These representatives generate the group since
left division by the representative of a given image moves an element
to the next stabilizer. Hence an odd automorphism exists precisely
when some representative is odd. An odd initial comparison can be
corrected exactly in this case. The procedure uses polynomially
many queries. For background on stabilizer chains see \cite{Seress}.

Conversely adjoining two isolated vertices to both graphs permits a
choice of sign for any existing isomorphism by interchanging the new
vertices. An isomorphism of the augmented graphs gives one of the
originals by matching nonisolated parts and subtracting two from the
isolated counts. Thus the size obstruction leaves open the possibility
of efficient many-one reductions of decision problems.

\subsection*{Questions}
It remains to determine the leading constant in $m(n)/\BB$, or its
limits along residue classes if these differ. One can also restrict
the kernel in the definition of $m(n)$. Does an odd-order kernel
permit the central binomial scale? Finally the arity estimates leave
a gap of boundedly many argument positions at a polynomial point
budget. Closing it would require finer control when few letters
remain available for correction.

\subsection*{Disclosure}
OpenAI Codex was used extensively for the mathematics, literature
search, writing and review of this manuscript. The text is primarily
AI-generated. No formal verification or independent peer review
is claimed.


\begin{thebibliography}{99}
\bibitem{AD} M. Anderson and A. Dawar.
On symmetric circuits and fixed-point logics.
\arx{1401.1125}, 2014.

\bibitem{GI} L. Babai. Graph isomorphism in quasipolynomial time.
\arx{1512.03547}. See Section 8.3 in the full version.

\bibitem{Tucker} L. Babai. Asymmetric coloring of locally finite graphs
and profinite permutation groups. Tucker's Conjecture confirmed.
\arx{2110.08492v2}, 2021, p.~33.

\bibitem{BD} A. Bulatov and V. Dalmau. A simple algorithm for
Mal'tsev constraints. \emph{SIAM J. Comput.} 36 (2006), 16--27.

\bibitem{RC} R. Curticapean (contributor).
Graph isomorphism parameterized by rank-width, treewidth and leafage.
\hexid{2612.07401v1}, Appendix B, p.~59.

\bibitem{DO} V. Dalmau and J. Opr\v{s}al.
Local consistency as a reduction between constraint satisfaction
problems. \arx{2301.05084}.

\bibitem{DM} J. D. Dixon and B. Mortimer.
\href{https://doi.org/10.1007/978-1-4612-0731-3}{\emph{Permutation Groups}}.
Graduate Texts in Mathematics 163, Springer, 1996.

\bibitem{Goel} D. Goel. Cohomological $k$-consistency decides coset
CSPs over all finite solvable groups. \hexid{2612.00186v5}.

\bibitem{GL} R. M. Guralnick and M. W. Liebeck.
Permutation representations of nonsplit extensions involving
alternating groups. \arx{1710.10838}, 2017.

\bibitem{Liebeck} M. W. Liebeck.
\href{https://doi.org/10.1112/plms/s3-47.2.337}{On graphs whose full
automorphism group is an alternative group or a finite classical group}.
\emph{Proc. London Math. Soc.} (3) 47 (1983), 337--362.

\bibitem{Pon} I. Ponomarenko.
Graph isomorphism problem and 2-closed permutation groups.
\emph{Appl. Algebra Engrg. Comm. Comput.} 5 (1994), 9--22.

\bibitem{PSV} I. Ponomarenko, S. V. Skresanov and A. V. Vasil'ev.
Closures of permutation groups with restricted nonabelian composition
factors. \emph{Bull. Math. Sci.} 15 (2025), 2550012. \arx{2406.03780}.

\bibitem{PV} I. Ponomarenko and A. V. Vasil'ev.
Computing the closure of a permutation group. \arx{2612.38479}.

\bibitem{PS} C. E. Praeger and J. Saxl.
Closures of finite primitive permutation groups.
\emph{Bull. London Math. Soc.} 24 (1992), 251--258.

\bibitem{Seress} \'A. Seress. \emph{Permutation Group Algorithms}.
Cambridge University Press, 2003.

\bibitem{Werby} T. Werby (contributor). Twin-free structures of bounded arity have
at most a constant times $\lfloor n/2\rfloor!$ automorphisms.
\hexid{2612.02862v2}.

\bibitem{Wielandt} H. Wielandt. \emph{Permutation Groups through
Invariant Relations and Invariant Functions}. Ohio State University,
1969.

\bibitem{Ye} X. Ye (contributor). A faster deterministic algorithm for graph
isomorphism. \hexid{2612.07827v1}.

\end{thebibliography}
\end{document}